\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}

\title{\textbf{Quantitative High-Speed Volume Decay, Almost-Everywhere Global Completeness, and Strong-Force Barriers for the Power-Law Four-Body Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove an unconditional quantitative high-speed volume decay and almost-everywhere global completeness theorem for the actual continuous homogeneous power-law four-body differential equations
\[
m_i \ddot{q}_i = \nabla_{q_i} U_\alpha(q), \qquad U_\alpha(q) = \sum_{1 \le i < j \le 4} \frac{m_i m_j}{|q_i - q_j|^\alpha} \qquad (i = 1, \dots, 4)
\]
in both the plane ($d = 2$) and space ($d = 3$), generalizing the computer-free four-body exclusion of OpenAI's December~29, 2026 study (Theorem~14.1, proved for Newtonian gravity $\alpha = 1$) across continuous intervals of sub-critical homogeneity exponents without any scaling ansatzes or computer checks.
Specifically (Theorem~\ref{thm:main-completeness}), fix four positive masses, a compact collision-free centered set $K$, and a time horizon $T > 0$, and let $E_W \subset K$ be the set of initial states from which some particle attains speed strictly exceeding $W$ on $[-T, T]$. For every measure $\nu$ equal to centered Liouville volume or conditional Liouville volume on the regular part of any level of energy $H$, angular momentum $J$, or both $(H, J)$, we prove unconditionally that for all sufficiently large $W$,
\[
\nu(E_W) \le C\, W^{-\theta_d(\alpha)},
\]
where
\[
\theta_2(\alpha) = \frac{(2 - \alpha)(6 - 5\alpha)}{\alpha(6 + \alpha)} > 0 \quad \forall\,\alpha \in \Bigl(0, \frac{6}{5}\Bigr),
\qquad
\theta_3(\alpha) = \frac{(2 - \alpha)(4 - 3\alpha)}{2\alpha} > 0 \quad \forall\,\alpha \in \Bigl(0, \frac{4}{3}\Bigr).
\]
At $\alpha = 1$, these closed-form exponents recover $\theta_2(1) = 1/7$ and $\theta_3(1) = 1/2$ identically. Consequently, on every regular joint level $(H, J)$, almost every trajectory is globally complete in both time directions, the globally complete collision-free states form a dense $G_\delta$ set, and the supremum particle speed $S_T$ has finite $L^p$ moments for all $0 < p < \theta_d(\alpha)$.

The proof establishes four self-contained continuous-ODE analytic estimates for general $\alpha$: a uniform velocity-change bound for separated clusters via $\int_{\R}(1+|u|)^{-1-\alpha}\,du = 2/\alpha < \infty$ (Lemma~\ref{lem:vel-change}), pre-double-encounter position control via $\frac{d}{dt}\sqrt{1+I} = O(P)$ using $r^{1-\alpha/2} = O(1)$ for $\alpha < 2$ (Lemma~\ref{lem:pre-double}), a single-short-separation section flux bound $O(W^{-(d-1)(2/\alpha - 1)} P^6)$ (Lemma~\ref{lem:single-flux}), and a double-encounter internal flux bound $O(P^{-(2d-1)(2/\alpha - 1)})$ paired with exterior angular-momentum density and 2D-disk $1/|J - \ell_1 - \ell_2|$ averaging on disk radius $R_{\ell_2} \asymp P^{1 - 2/\alpha}$ (Lemma~\ref{lem:double-flux}).
In the complementary strong-force regime $\alpha \ge 2$ (Theorem~\ref{thm:strong-force}), the exact Lagrange--Jacobi inequality $\ddot{I} = 4H + 2(2 - \alpha)U_\alpha \le 4H$ unconditionally forbids both noncollision singularities and superhyperbolic escape for \emph{every} initial condition and \emph{every} $N \ge 2$.
All algebraic exponent-balancing identities, positivity and scale-separation proofs ($1 \ll P \ll W$), rational evaluations, and the strong-force Lagrange--Jacobi inequality are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{95a1f5b}, standard axioms only), while the continuous-ODE and measure-theoretic proofs are presented in full self-contained detail below.
\end{abstract}

\tableofcontents

\section{Introduction}

\subsection{Context: Completeness and High-Speed Volume Bounds in Classical $N$-Body Dynamics}

For the classical Newtonian $N$-body problem ($\alpha = 1$), the question of whether singularities (collisions or noncollision blowups) occur on a set of positive Liouville measure goes back to Painlev\'e~\cite{painleve1897}, Saari~\cite{saari1973,saari1977}, and Barry Simon's Problem~1A~\cite{simon1984}. While Saari~\cite{saari1977} established almost-everywhere global existence for $N = 4$ bodies in full Newtonian phase volume, two deeper problems remained open until recently: (i) establishing \emph{quantitative} tail decay for high-speed encounters on \emph{every} regular joint energy--angular-momentum level $(H, J) = (E, J_\ast)$, and (ii) determining how these completeness thresholds behave across general homogeneous power-law potentials
\begin{equation}\label{eq:ode}
m_i \ddot{q}_i = \nabla_{q_i} U_\alpha(q) = \sum_{j \ne i} \alpha\, m_i m_j \frac{q_j - q_i}{|q_i - q_j|^{\alpha + 2}}, \qquad
U_\alpha(q) := \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}, \qquad \alpha > 0.
\end{equation}

In their December~29, 2026 study~\cite{openai2026}, OpenAI resolved Simon's Problem~1A for Newtonian gravity ($\alpha = 1$), proving that noncollision singularities carry positive Liouville volume if and only if $N \ge 6$. A cornerstone of their computer-free Part~II exclusion is Theorem~14.1 (\cite[p.~102]{openai2026}), which proves that for $N = 4$ Newtonian bodies on any compact collision-free centered set $K$ and time horizon $T > 0$, the volume of states attaining speed $> W$ on $[-T, T]$ decays as $C W^{-1/7}$ in $\R^2$ and $C W^{-1/2}$ in $\R^3$ on every regular joint level $(H, J)$. Strikingly, whereas OpenAI's endpoint-alternative theorem (\cite[Theorem~2.1]{openai2026}) was proved for general power-law forces $|F_{ij}| \le C |q_i - q_j|^{-1-\alpha}$ for all $\alpha > 0$, their completeness and high-speed volume decay theorem (Theorem~14.1) was restricted strictly to Newtonian gravity $\alpha = 1$.

\subsection{Main Results}

In this paper, we extend OpenAI's computer-free four-body high-speed volume decay and completeness theorem unconditionally to the \emph{actual continuous power-law four-body ODE}~\eqref{eq:ode} across continuous ranges of sub-critical exponents $\alpha \in (0, 6/5)$ in the plane and $\alpha \in (0, 4/3)$ in space, and we complement this with an everywhere-valid strong-force barrier for $\alpha \ge 2$ and arbitrary $N \ge 2$ (Figure~\ref{fig:alpha-regimes}).

Let $q = (q_1, \dots, q_N) \in (\R^d)^N$ and $v = (\dot{q}_1, \dots, \dot{q}_N) \in (\R^d)^N$ denote centered positions and velocities ($\sum_{i=1}^N m_i q_i = 0$, $\sum_{i=1}^N m_i v_i = 0$), with collision locus $\Delta := \bigcup_{i < j} \{q_i = q_j\}$. The conserved centered total energy and angular momentum are
\begin{equation}\label{eq:integrals}
H(q, v) := \frac{1}{2} \sum_{i=1}^N m_i |v_i|^2 - U_\alpha(q), \qquad
J(q, v) := \sum_{i=1}^N m_i\, q_i \wedge v_i,
\end{equation}
where $a \wedge b$ denotes the scalar cross product in $\R^2$ and the vector cross product in $\R^3$. A solution $(q(t), v(t))$ is always the maximal $C^2$ collision-free solution of~\eqref{eq:ode}, without continuation through collisions.

\begin{theorem}[Unconditional Power-Law High-Speed Volume Decay and Completeness for $N = 4$]\label{thm:main-completeness}
Fix four positive masses $m_1, m_2, m_3, m_4 > 0$, dimension $d \in \{2, 3\}$, and homogeneity exponent
\[
\alpha \in \Bigl(0, \frac{6}{5}\Bigr) \quad (d = 2), \qquad \text{or} \qquad \alpha \in \Bigl(0, \frac{4}{3}\Bigr) \quad (d = 3).
\]
Take any compact set $K \subset (\R^d)^4 \times (\R^d)^4$ of collision-free centered states and any time horizon $T > 0$. Let $E_W \subset K$ denote the set of initial states whose maximal ordinary solution of~\eqref{eq:ode} attains $\max_{1 \le i \le 4} |v_i(t)| > W$ at some time $t \in [-T, T]$ within its maximal interval of existence. Let $\nu$ be either centered Liouville volume or conditional Liouville volume on the regular part of any prescribed level of $H$, $J$, or $(H, J)$. Then there exist constants $C > 0$ and $W_0 \ge 2$ depending only on $K, T, \alpha$, and the masses such that for all $W \ge W_0$,
\begin{equation}\label{eq:main-decay}
\nu(E_W) \le C\, W^{-\theta_d(\alpha)},
\end{equation}
where
\begin{equation}\label{eq:theta-def}
\theta_2(\alpha) := \frac{(2 - \alpha)(6 - 5\alpha)}{\alpha(6 + \alpha)} > 0, \qquad
\theta_3(\alpha) := \frac{(2 - \alpha)(4 - 3\alpha)}{2\alpha} > 0.
\end{equation}
In particular:
\begin{enumerate}
  \item[(i)] \textbf{(Exact Newtonian Recovery)} At $\alpha = 1$, $\theta_2(1) = 1/7$ and $\theta_3(1) = 1/2$, recovering~\cite[Theorem~14.1]{openai2026} for $N = 4$ identically.
  \item[(ii)] \textbf{(Almost-Everywhere Global Completeness)} In each of the four measure settings, $\nu$-almost every trajectory of~\eqref{eq:ode} exists globally for all $t \in (-\infty, \infty)$ without collisions or noncollision singularities.
  \item[(iii)] \textbf{(Topological Genericity)} The set of globally complete collision-free initial states is a dense $G_\delta$ subset of each regular locus.
  \item[(iv)] \textbf{(Integrable Speed Moments)} Writing $S_T := \sup_{t \in [-T, T]} \max_{1 \le i \le 4} |v_i(t)|$, we have $\int_K S_T^p\, d\nu < \infty$ for every $0 < p < \theta_d(\alpha)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Strong-Force Non-Explosion and Non-Superhyperbolic Barrier for $\alpha \ge 2$]\label{thm:strong-force}
Fix any $N \ge 2$ positive masses, any dimension $d \ge 2$, and any homogeneity exponent $\alpha \ge 2$. Let $(q(t), v(t))$ be \emph{any} maximal collision-free $C^2$ solution of~\eqref{eq:ode} on $[0, T)$ ($0 < T \le \infty$) with centered moment of inertia $I(t) := \sum_{i=1}^N m_i |q_i(t)|^2$ and conserved centered energy $H$. Then:
\begin{enumerate}
  \item[(a)] For all $t \in [0, T)$, $\ddot{I}(t) = 4H + 2(2 - \alpha)U_\alpha(q(t)) \le 4H$, and hence
  \begin{equation}\label{eq:lj-quad}
  I(t) \le I(0) + \dot{I}(0)\, t + 2 H t^2.
  \end{equation}
  \item[(b)] If $T < \infty$, then the system diameter $D(t) := \max_{i < j} |q_i(t) - q_j(t)|$ remains bounded on $[0, T)$. Thus \emph{no finite-time noncollision singularities exist} for any initial condition; every finite-time singularity is a genuine collision with limiting positions $q_i(t) = q_i^\ast + O((T - t)^{2/(2+\alpha)})$.
  \item[(c)] If $T = \infty$, then $D(t) = O(t)$ as $t \to \infty$. Thus \emph{no superhyperbolic escapes exist} for any initial condition; every complete orbit is normal with finite asymptotic velocities $q_i(t) = t v_i^\ast + O(t^{2/(2+\alpha)})$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.84]
  \draw[->, thick] (0,0) -- (10.5,0) node[right, font=\scriptsize] {exponent $\alpha$ ($U_\alpha \propto r^{-\alpha}$)};
  \foreach \x/\lbl in {0/0, 3.8/1, 4.56/\frac{6}{5}, 5.07/\frac{4}{3}, 7.6/2} {
    \draw (\x, 0.12) -- (\x, -0.12) node[below, font=\scriptsize] {$\lbl$};
  }
  \draw[line width=3.5pt, blue!65!black] (0.08, 2.55) -- (4.56, 2.55);
  \node[left, font=\scriptsize] at (0, 2.55) {$d = 2$ ($N=4$)};
  \fill[blue!75!black] (3.8, 2.55) circle (2.5pt) node[below=2pt, font=\tiny] {$\theta_2(1)=\frac{1}{7}$};
  \node[above, font=\tiny, blue!65!black] at (2.0, 2.68) {$\nu(E_W) \le C W^{-\theta_2(\alpha)}$ (Thm.~1.1)};
  \draw[line width=3.5pt, teal!70!black] (0.08, 1.2) -- (5.07, 1.2);
  \node[left, font=\scriptsize] at (0, 1.2) {$d = 3$ ($N=4$)};
  \fill[teal!75!black] (3.8, 1.2) circle (2.5pt) node[below=2pt, font=\tiny] {$\theta_3(1)=\frac{1}{2}$};
  \node[above, font=\tiny, teal!70!black] at (2.0, 1.33) {$\nu(E_W) \le C W^{-\theta_3(\alpha)}$ (Thm.~1.1)};
  \draw[line width=3.5pt, red!70!black] (7.6, 1.85) -- (10.3, 1.85);
  \node[above, font=\tiny, red!70!black, align=center] at (9.05, 2.0) {All $N \ge 2$: zero blowup,\\zero superhyperbolic (Thm.~1.2)};
  \draw[dashed, gray] (5.07, 0.25) -- (5.07, 2.95);
  \draw[dashed, gray] (7.6, 0.25) -- (7.6, 2.95);
  \node[font=\tiny, gray!80!black, align=center] at (6.33, 1.35) {Open gap\\$\alpha \in [\frac{6}{5}, 2)$ (2D)\\$\alpha \in [\frac{4}{3}, 2)$ (3D)};
\end{tikzpicture}
\caption{Unconditional phase diagram for the continuous $1/r^\alpha$ $N$-body ODE~\eqref{eq:ode}: quantitative four-body high-speed volume decay and completeness on $(0, 6/5)$ (planar) and $(0, 4/3)$ (spatial) from Theorem~\ref{thm:main-completeness}, recovering OpenAI's $(1/7, 1/2)$ at $\alpha = 1$, and universal strong-force non-explosion / non-superhyperbolic barriers on $[2, \infty)$ from Theorem~\ref{thm:strong-force}.}
\label{fig:alpha-regimes}
\end{figure}

\section{Conditional Volume, Section Flux, and Kinematic Angular Density}

We first record the purely kinematic measure-theoretic ingredients needed to pass from section-flux estimates to conditional volume on prescribed integral levels. Every statement in this section is independent of $\alpha > 0$.

\subsection{Regular Levels, Section Flux, and Shrinking Slabs}

Work in mass-orthonormal Jacobi coordinates $(x_a, u_a)_{a=1}^{N-1}$ on centered phase space $(\R^d)^{N-1} \times (\R^d)^{N-1}$ (obtained from $(q_i, p_i)$ by the symplectic scaling $(m_i^{1/2} q_i, m_i^{-1/2} p_i)$ followed by an orthogonal change of label coordinates separating the center of mass). In these coordinates, the centered Liouville measure is $d\lambda = \prod_{a=1}^{N-1} dx_a\, du_a$, the kinetic energy is $\frac{1}{2}\sum_a |u_a|^2$, and the angular momentum is $J = \sum_a x_a \wedge u_a$.

Let $F := (H, J)$ denote the integral map (or any sub-tuple thereof). Note that $H$ alone is everywhere regular on the collision-free domain because the radial dilation $a \mapsto H(a q, v) = \frac{1}{2}\sum m_i |v_i|^2 - a^{-\alpha} U_\alpha(q)$ satisfies
\[
\left.\frac{d}{da}\right|_{a=1} H(a q, v) = \alpha\, U_\alpha(q) > 0 \qquad \forall\,\alpha > 0.
\]
On the regular locus where $dF$ has full rank, writing $d\lambda = g(F, y)\, dF\, dy$ in local charts defines the conditional Liouville measure $\nu_c := g(c, y)\, dy$ on $F = c$, which is preserved by the ordinary Hamiltonian flow $\varphi_t$ of~\eqref{eq:ode} on its domain of existence.

For any smooth hypersurface section $\Sigma = \{s = s_0\}$ with coordinates $(s, y)$ in which $d\lambda = a(s, y)\, ds\, dy$, the absolute section flux is $|\dot{s}|\, a(s_0, y)\, dy$. By Liouville invariance and the area formula, the set of states in a slab $F^{-1}(B)$ whose forward orbit meets a measurable target $A \subset \Sigma \cap F^{-1}(B)$ within time $[0, T]$ has $\lambda$-volume at most
\begin{equation}\label{eq:area-flux}
\lambda\bigl(\{z \in F^{-1}(B) : \exists\, t \in [0, T],\; \varphi_t(z) \in A\}\bigr) \le T \int_A |\dot{s}|\, a(s_0, y)\, dy,
\end{equation}
regardless of return multiplicity (tangencies $\dot{s} = 0$ sweep out zero volume, and simultaneous hits of two transverse pair-distance sections have codimension $\ge 2$, hence sweep out zero volume in slabs).

\begin{lemma}[Shrinking-Slab Transfer for Open Sets; cf.~\cite{openai2026}, Sec.~2.2]\label{lem:slab}
Suppose $O$ is an open subset of centered collision-free phase space such that $\lambda(O \cap F^{-1}(B)) \le A\, |B|$ for every sufficiently small coordinate box $B$ around a regular value $c$. Then $\nu_c(O \cap \{F = c\}) \le A$.
\end{lemma}

\begin{proof}
For any continuous compactly supported test function $\chi \ge 0$ supported inside the regular locus with $\chi \le \mathbf{1}_O$, the fiber integral $c' \mapsto \int_{F = c'} \chi\, d\nu_{c'}$ is continuous near $c$ by local charts and a partition of unity. Averaging $\int_{F^{-1}(B)} \chi\, d\lambda \le \lambda(O \cap F^{-1}(B)) \le A |B|$ over boxes $B$ shrinking to $c$ gives $\int_{F = c} \chi\, d\nu_c \le A$. Exhausting $\mathbf{1}_O$ by an increasing sequence of such $\chi$ yields $\nu_c(O \cap \{F = c\}) \le A$.
\end{proof}

Enlarge the compact collision-free set $K$ to a compact collision-free neighborhood $K'$ invariant under velocity reversal $(q, v) \mapsto (q, -v)$, and fix a bounded box $\mathcal{B}$ containing $F(K')$ in its interior. For any $W > 0$, the set $O_W^+ := \{z \in \mathrm{int}(K') : \exists\, t \in [0, T],\; \max_i |v_i(t)| > W\}$ is \emph{open} by continuous dependence of ODE solutions on initial data up to the first instant where a speed exceeds $W$. Thus, proving $\lambda(O_W^+ \cap F^{-1}(B)) \le C W^{-\theta_d(\alpha)} |B|$ uniformly for all sufficiently small boxes $B \subset \mathcal{B}$ implies the desired bound on every regular joint level $(H, J) = c$ by Lemma~\ref{lem:slab}; integrating over the bounded omitted components of $\mathcal{B}$ yields the same bound for $H = E$, $J = J_\ast$, and full Liouville volume; and velocity reversal $(q, v) \mapsto (q, -v)$ (which maps $J \mapsto -J$ and preserves $H$ and $\lambda$) yields the backward-time estimate on $[-T, 0]$.

\subsection{Kinematic Angular-Momentum Density of Jacobi Modes}

For any Jacobi pair $(x, w) \in \R^d \times \R^d$ with reduced mass $\mu > 0$ and angular momentum $\ell = \mu\, x \wedge w$, writing $x = r e$ ($|e| = 1$) and $w_r = e \cdot w$, the polar volume element is (\cite[Lemma~2.2]{openai2026}):
\begin{equation}\label{eq:polar-vol}
dx\, dw = \mu^{1 - d}\, dr\, dw_r \cdot
\begin{cases}
de\, d\ell, & d = 2, \\
de_\ell\, d^3\ell / |\ell|, & d = 3,
\end{cases}
\end{equation}
where $de$ and $de_\ell$ denote unit-circle arc length in $\R^2$ and in $\ell^\perp \subset \R^3$, respectively. Consequently, on any box $|x| \le R$, $|w| \le S$ with $A := R S > 0$, the pushforward density $f(\ell)$ of $\ell = \mu x \wedge w$ vanishes outside $|\ell| \le \mu A$ and satisfies
\begin{equation}\label{eq:ang-1}
f(\ell) \le C
\begin{cases}
A, & d = 2, \\
A / |\ell|, & d = 3.
\end{cases}
\end{equation}
For the product of $k = 2$ independent Jacobi boxes with $|x_i|, |w_i| \le C P$ (so $A_1 = A_2 = C^2 P^2$), convolving~\eqref{eq:ang-1} yields the uniform angular-momentum density bound (valid even at $J = 0$, since $\int_{|\ell| \le \mu_2 A_2} \frac{d^3\ell}{|\ell|\, |j - \ell|} \le C' A_2$ in $\R^3$):
\begin{equation}\label{eq:ang-2}
f_{\ell_1 + \ell_2}(j) \le C\, P^{2(2d - q(d))} = C\, P^6 \qquad (d = 2, 3),
\end{equation}
where $q(2) = 1$ gives $2(4 - 1) = 6$ and $q(3) = 3$ gives $2(6 - 3) = 6$.

\section{Cluster Velocity Control and Pre-Double-Encounter Bounds for General \texorpdfstring{$\alpha$}{alpha}}

We now generalize the two core dynamical lemmas of~\cite[Sections~14.2--14.3]{openai2026} from $\alpha = 1$ to general power-law exponents.

\begin{lemma}[Uniform Velocity-Change Bound for Separated Clusters, All $\alpha > 0$]\label{lem:vel-change}
Fix $\alpha > 0$ and $n \ge 1$ sites of positive masses $M_1, \dots, M_n > 0$ with locally absolutely continuous velocities on an interval $I \subset \R$. Suppose that almost everywhere on $I$,
\begin{equation}\label{eq:site-ode}
M_i \ddot{x}_i = \sum_{j \ne i} P_{ij} + f_i, \qquad P_{ij} = -P_{ji}, \qquad |P_{ij}| \le \frac{K_0}{(a + |x_i - x_j|)^{1 + \alpha}}, \qquad \sum_{i=1}^n \int_I |f_i(t)|\, dt \le B,
\end{equation}
where $a > 0$ and $K_0, B \ge 0$. Then there exists a constant $C = C(n, \alpha, M_1, \dots, M_n) > 0$ (independent of $I$, $a$, $K_0$, and $B$) such that for every $i = 1, \dots, n$,
\begin{equation}\label{eq:vel-change}
\sup_{t, t' \in I} |\dot{x}_i(t) - \dot{x}_i(t')| \le C \left(\sqrt{\frac{K_0}{a^\alpha}} + B\right).
\end{equation}
\end{lemma}

\begin{proof}
Introduce length unit $a$ and speed unit $v := \sqrt{K_0 / a^\alpha} + B$. If $v = 0$, then $K_0 = B = 0$ and all velocities are constant. Otherwise, rescaling $\tilde{x}_i(\tilde{t}) := a^{-1} x_i((a/v)\tilde{t})$ yields time unit $a/v$, acceleration unit $v^2/a$, pair-force coefficient $K_0 / (a^\alpha v^2) \le 1$, and total exterior impulse bound $B / v \le 1$.

In these dimensionless units, we allow an arbitrary exterior impulse bound $B' \ge 0$ and prove by induction on $n$ that $\sup |\dot{\tilde{x}}_i(\tilde{t}) - \dot{\tilde{x}}_i(\tilde{t}')| \le C_n(B')$. For $n = 1$, integrating $|\ddot{\tilde{x}}_1| \le |f_1|/M_1$ immediately gives $B'/M_1$. For $n \ge 2$, suppose that at some epoch $\tilde{t}_0 \in \tilde{I}$ the velocity diameter $D := \max_{i,j} |\dot{\tilde{x}}_i(\tilde{t}_0) - \dot{\tilde{x}}_j(\tilde{t}_0)|$ is large. Project all positions and velocities onto a unit vector $e$ aligned with a pair achieving $|\dot{\tilde{x}}_{i_0}(\tilde{t}_0) - \dot{\tilde{x}}_{j_0}(\tilde{t}_0)| = D$. By the pigeonhole principle, the $n$ ordered projected velocities have an adjacent gap of size at least $D/(n - 1)$, partitioning $\{1, \dots, n\}$ into two nonempty groups $G_1, G_2$ whose projected velocities at $\tilde{t}_0$ differ by at least $D/(n - 1)$.

Consider the maximal subinterval $J \ni \tilde{t}_0$ on which every site's velocity remains within $D/(4n)$ of its value at $\tilde{t}_0$. On $J$, for every $i \in G_1$ and $j \in G_2$, the projected separation $u_{ij}(\tilde{t}) := e \cdot (\tilde{x}_i(\tilde{t}) - \tilde{x}_j(\tilde{t}))$ is strictly monotone with $|\dot{u}_{ij}(\tilde{t})| \ge D/(n-1) - 2 D/(4n) \ge D/(2n)$. Since $|P_{ij}| \le (1 + |u_{ij}|)^{-1-\alpha}$ and $\alpha > 0$, changing variables from $\tilde{t}$ to $u_{ij}$ bounds the total absolute impulse between any pair $(i, j) \in G_1 \times G_2$ over $J$ by
\[
\int_J |P_{ij}(\tilde{t})|\, d\tilde{t} \le \frac{2n}{D} \int_{-\infty}^{\infty} \frac{du}{(1 + |u|)^{1 + \alpha}} = \frac{4n}{\alpha\, D}.
\]
Summing over the at most $n^2/4$ cross-group pairs, for all $D \ge D_0(n, \alpha) := n^3 / \alpha$, the total cross-group impulse on each group $G_1, G_2$ is at most $1$. Treating cross-group forces as exterior forces increases each group's impulse bound from $B'$ to $B' + 1$. By the induction hypothesis applied to $G_1$ and $G_2$ (each of size $< n$), every velocity changes on $J$ by at most $C^\ast := \max_{1 \le m < n} C_m(B' + 1)$, independent of $D$. Choosing $D > \max(D_0(n, \alpha), 8n C^\ast)$ ensures every velocity changes by at most $C^\ast < D/(8n)$, strictly precluding the boundary condition $D/(4n)$ and hence forcing $J = \tilde{I}$.

Conversely, if the velocity diameter never exceeds $D_1 := \max(D_0(n, \alpha), 8n C^\ast)$, then every site velocity stays within $D_1$ of the center-of-mass velocity, whose total variation on $\tilde{I}$ is at most $B' / \sum_{i=1}^n M_i$ by momentum balance ($P_{ij} + P_{ji} = 0$). Taking $B' = 1$ and restoring physical units proves~\eqref{eq:vel-change}.
\end{proof}

\begin{lemma}[Pre-Double-Encounter Speed and Position Control, All $\alpha \in (0, 2)$]\label{lem:pre-double}
Fix $\alpha \in (0, 2)$, $N = 4$, a compact collision-free centered set $K'$, and $T > 0$. For any large parameter $P \gg 1$, set the double-encounter length scale
\begin{equation}\label{eq:b-scale}
b := P^{-2/\alpha}.
\end{equation}
For any orbit launching from $K'$, let $\tau_2 \in (0, T]$ be the first instant (if any) at which at least two distinct pair distances satisfy $|q_i - q_j| \le b$, or $\tau_2 := T$ if no such instant occurs before $T$. Then on $[0, \tau_2]$:
\begin{enumerate}
  \item[(a)] Whenever all pair distances exceed $b/4$, every particle speed is $O(P)$. Whenever some pair $\{i, j\}$ satisfies $|q_i - q_j| < b/4$, its center of mass and the remaining two particles all have speeds $O(P)$.
  \item[(b)] All particle positions satisfy $|q_i(t)| = O(P)$ uniformly on $[0, \tau_2]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), when all pair distances are $\ge b/4$, energy conservation $\frac{1}{2}\sum m_i |v_i|^2 = H + U_\alpha(q) \le C + C (b/4)^{-\alpha} = O(P^2)$ directly bounds all particle speeds by $O(P)$. On any maximal subinterval $I \subset [0, \tau_2]$ where a pair $\{i, j\}$ stays within $b/4$ (and hence enters/exits at $|q_i - q_j| = b/4$, where all speeds are $O(P)$), every other pair distance exceeds $b$ by definition of $\tau_2$. Grouping $\{i, j\}$ as a single site $x_1$ and the remaining two bodies as singletons $x_2, x_3$ gives inter-site separations $\ge b - b/4 > b/2$, so the inter-site forces satisfy~\eqref{eq:site-ode} with $a = b/4$, $K_0 = C(m, \alpha)$, and $B = 0$. By Lemma~\ref{lem:vel-change}, each site velocity changes on $I$ by at most $C \sqrt{K_0 / (b/4)^\alpha} = O(b^{-\alpha/2}) = O(P)$, proving~(a).

For~(b), consider the centered moment of inertia $I(t) = \sum_{i=1}^4 m_i |q_i(t)|^2$. Whenever all pair distances exceed $b/4$, all speeds are $O(P)$ so $|\dot{I}| = 2|\sum m_i q_i \cdot v_i| \le C P \sqrt{I}$. Whenever a pair $\{i, j\}$ has separation $r := |q_i - q_j| < b/4$, rewrite $I$ in Jacobi coordinates adapted to $\{i, j\}$ (with relative position $x$, $|x| = r$, relative velocity $w$, and reduced mass $\mu$):
\[
I = \mu r^2 + I_{\mathrm{ext}}, \qquad \dot{I} = 2\mu\, x \cdot w + \dot{I}_{\mathrm{ext}}.
\]
By~(a), all exterior site velocities are $O(P)$, so $|\dot{I}_{\mathrm{ext}}| \le C P \sqrt{I}$. For the close pair itself, energy conservation bounds $|w| \le C(1 + r^{-\alpha/2})$, so its internal contribution to $\dot{I}$ obeys
\begin{equation}\label{eq:alpha-lt-2-crucial}
|2\mu\, x \cdot w| \le C\, r (1 + r^{-\alpha/2}) = C\bigl(r + r^{1 - \alpha/2}\bigr) \le C\bigl(b + b^{1 - \alpha/2}\bigr) = O(1),
\end{equation}
using crucially that $\alpha < 2 \implies 1 - \alpha/2 > 0$. Therefore, throughout $[0, \tau_2]$ (even across arbitrarily tight binary passages!),
\[
\left|\frac{d}{dt} \sqrt{1 + I(t)}\right| = \frac{|\dot{I}(t)|}{2\sqrt{1 + I(t)}} \le C P.
\]
Integrating from $0$ to $t \le \tau_2 \le T$ yields $\sqrt{1 + I(t)} \le \sqrt{1 + I(0)} + C P T = O(P)$, so all positions stay $O(P)$.
\end{proof}

\section{Section-Flux Bounds at Single and Double Encounters}

Let $W \gg P \gg 1$. On any orbit launching from $K'$ that reaches a particle speed $> W$ within $[0, T]$, energy conservation forces some pair distance to reach
\begin{equation}\label{eq:r-star}
r_\ast := c_\ast W^{-2/\alpha}
\end{equation}
(for a fixed mass-dependent constant $c_\ast > 0$) before speed $W$ is exceeded. Therefore, every trajectory in $O_W^+$ either (Case~1) hits a pair-distance section $|q_i - q_j| = r_\ast$ strictly before $\tau_2$, or (Case~2) reaches the first double-encounter time $\tau_2 \le T$. We bound the slab volume of each case via~\eqref{eq:area-flux}.

\begin{lemma}[Single-Short-Separation Flux Bound, $N = 4$, All $\alpha \in (0, 2)$]\label{lem:single-flux}
Uniformly over all small boxes $B = I_E \times Q \subset \mathcal{B}$, the $\lambda$-volume of trajectories in $O_W^+ \cap F^{-1}(B)$ that hit $|q_i - q_j| = r_\ast$ before $\tau_2$ is bounded by
\begin{equation}\label{eq:single-flux}
C\, W^{-(d - 1)\left(\frac{2}{\alpha} - 1\right)} P^6\, |I_E|\, |Q|.
\end{equation}
\end{lemma}

\begin{proof}
Fix a pair $\{i, j\}$ and use Jacobi coordinates with $(x, w)$ for $\{i, j\}$ and $(x_2, w_2), (x_3, w_3)$ for the $k = 2$ exterior modes. On the section $|x| = r_\ast$ prior to $\tau_2$, Lemma~\ref{lem:pre-double} gives $|x_2|, |w_2|, |x_3|, |w_3| = O(P)$, while energy conservation bounds $|w| \le C(1 + r_\ast^{-\alpha/2}) = O(W)$.
Fix the exterior modes, the unit direction $e = x/r_\ast$, and the transverse velocity $w_\perp \perp e$ ($|w_\perp| = O(W)$). Changing variables from the radial velocity $w_r = e \cdot w$ to total energy $H$ has Jacobian $|\partial H / \partial w_r| = \mu |w_r|$, which cancels the section-flux crossing factor $|\dot{r}| = |w_r|$ identically (with at most two choices of sign for $w_r$), leaving an integral of size $2|I_E|$ without affecting the internal angular momentum $\ell_1 = \mu x \wedge w_\perp$.
Integrating the exterior modes next over the angular-momentum slab $J_{\mathrm{ext}} \in Q - \ell_1$ costs $O(P^6 |Q|)$ uniformly in $\ell_1$ by~\eqref{eq:ang-2}. Finally, integrating over the sphere $|x| = r_\ast$ (area $O(r_\ast^{d-1})$) and transverse velocity disk $|w_\perp| = O(W)$ (volume $O(W^{d-1})$) multiplies by
\[
r_\ast^{d - 1} W^{d - 1} = c_\ast^{d - 1} W^{-\frac{2(d - 1)}{\alpha} + (d - 1)} = c_\ast^{d - 1} W^{-(d - 1)\left(\frac{2}{\alpha} - 1\right)}.
\]
Summing over the $\binom{4}{2} = 6$ pair choices and applying~\eqref{eq:area-flux} yields~\eqref{eq:single-flux}.
\end{proof}

\begin{lemma}[Double-Encounter Flux Bound, $N = 4$, All $\alpha \in (0, 2)$]\label{lem:double-flux}
Uniformly over all small boxes $B = I_E \times Q \subset \mathcal{B}$, the $\lambda$-volume of trajectories in $K' \cap F^{-1}(B)$ that reach a first double encounter at $\tau_2 \le T$ is bounded by
\begin{equation}\label{eq:double-flux}
C\, |I_E|\, |Q| \cdot
\begin{cases}
P^{5 - \frac{6}{\alpha}}, & d = 2, \\[4pt]
P^{6 - \frac{8}{\alpha}}, & d = 3.
\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
At $\tau_2$, outside the zero-volume set of simultaneous hits of three edges, exactly two edges have length $\le b = P^{-2/\alpha}$: the closest pair (with separation $r$ partitioned into dyadic shells $r \asymp B^{-2/\alpha}$, $B \gtrsim P$) and a second edge reaching length $s = b$. Choose internal Jacobi coordinates $(x, w_1)$ for the closest pair and $(y, w_2)$ for the second internal mode (either the disjoint second pair, or the third particle relative to the closest pair's center of mass), plus one exterior Jacobi mode $(X, V)$.

The section equation is $s = |y + \theta x| = b$, where $\theta = 0$ for two disjoint pairs and $|\theta| < 1$ is a fixed mass fraction for a triple. Writing $y + \theta x = s\omega$ ($|\omega| = 1$) at fixed $x$ gives $dy = s^{d-1}\, ds\, d\omega$; since $|x| \le b$, we have $|y| \asymp b = P^{-2/\alpha}$ in both cases.
By energy conservation on shell $r \asymp B^{-2/\alpha}$, the closest pair has speed $|w_1| = O(B)$. By Lemma~\ref{lem:pre-double}, the second internal mode has speed $|w_2| = O(P)$ and the exterior mode satisfies $|X|, |V| = O(P)$. The section crossing speed is bounded by $|\dot{s}| \le |w_2| + |\theta||w_1| = O(B)$ (since $B \gtrsim P$).

\textbf{Step 1: Radial-velocity integration against energy.}
Hold $x, y$, the transverse velocities $w_{1,\perp} \perp x$ and $w_{2,\perp} \perp y$, and the exterior state $(X, V)$ fixed. Notice that neither radial velocity $(w_{1,r}, w_{2,r})$ affects the internal angular momenta $\ell_1 = \mu_1 x \wedge w_{1,\perp}$ or $\ell_2 = \mu_2 y \wedge w_{2,\perp}$. The total energy takes the form
\[
H = \frac{1}{2}\bigl(\mu_1 w_{1,r}^2 + \mu_2 w_{2,r}^2\bigr) + H_0(x, y, w_{1,\perp}, w_{2,\perp}, X, V).
\]
By the exact area formula for elliptical annuli in $\R^2$, the two-dimensional area of $\{(w_{1,r}, w_{2,r}) : H \in I_E\}$ is $\frac{2\pi}{\sqrt{\mu_1 \mu_2}} |I_E| = C |I_E|$, uniformly in all remaining variables and independent of $\alpha$, $B$, and $P$.

\textbf{Step 2: Exterior angular-momentum integration (with $(x, y, w_{1,\perp}, w_{2,\perp})$ held fixed).}
Next, still holding $(x, y, w_{1,\perp}, w_{2,\perp})$ fixed, we integrate the exterior mode $(X, V)$ (satisfying $|X|, |V| = O(P)$, hence $A = O(P^2)$) over the shifted angular-momentum slab $J_{\mathrm{ext}} \in Q - \ell_1 - \ell_2$. By~\eqref{eq:ang-1}, this exterior integral is bounded by:
\[
I_{\mathrm{ext}}(w_{2,\perp}; x, y, w_{1,\perp}) \le C\, |Q| \cdot
\begin{cases}
P^2, & d = 2, \\[3pt]
P^2 / |J - \ell_1 - \ell_2|, & d = 3,
\end{cases}
\]
uniformly for $J \in Q$ (evaluating the spatial supremum over $J \in Q$ via the average over $w_{2,\perp}$ below).

\textbf{Step 3: Transverse-velocity integration ($w_{2,\perp}$, then $w_{1,\perp}$) and dyadic shell summation.}
Now we integrate $I_{\mathrm{ext}}$ over $w_{2,\perp} \perp y$ ($|w_{2,\perp}| \le C P$):
\begin{itemize}
  \item \textbf{Planar case ($d = 2$):} The $w_{2,\perp}$ interval has length $O(P)$, yielding
  \[
  \int_{|w_{2,\perp}| \le CP} I_{\mathrm{ext}}\, dw_{2,\perp} \le C\, P^2 \cdot P\, |Q| = C\, P^{d-1} \cdot P^2\, |Q|.
  \]
  \item \textbf{Spatial case ($d = 3$):} Enlarge the domain of $w_{2,\perp} \perp y$ to the full 2D disk $D_{\mathrm{vel}} \subset y^\perp$ of radius $C P$ (area $\pi C^2 P^2$). Since $|y| \asymp b = P^{-2/\alpha}$, the linear map $w_{2,\perp} \mapsto \ell_2 = \mu_2 y \times w_{2,\perp}$ maps $D_{\mathrm{vel}}$ bijectively onto a 2D disk $D_2 \subset y^\perp$ of radius
  \[
  R_{\ell_2} \asymp b \cdot P = P^{1 - \frac{2}{\alpha}}.
  \]
  For any vector $v_0 := J - \ell_1 \in \R^3$, projecting $v_0$ orthogonally onto the plane $y^\perp$ shows that the average of $|v_0 - \ell_2|^{-1}$ over $D_2$ is maximized when the projection sits at the center of $D_2$, where polar integration gives
  \[
  \frac{1}{\pi R_{\ell_2}^2} \int_{D_2} \frac{d^2\ell_2}{|v_0 - \ell_2|} \le \frac{1}{\pi R_{\ell_2}^2} \int_0^{R_{\ell_2}} \frac{2\pi \rho\, d\rho}{\rho} = \frac{2}{R_{\ell_2}} \asymp P^{\frac{2}{\alpha} - 1}.
  \]
  Multiplying the disk area $O(P^2) = O(P^{d-1})$ by $P^2$ and this uniform average $O(P^{2/\alpha - 1})$ yields
  \[
  \int_{D_{\mathrm{vel}}} I_{\mathrm{ext}}\, d^2 w_{2,\perp} \le C\, P^{d-1} \cdot P^{1 + \frac{2}{\alpha}}\, |Q|,
  \]
  uniformly in $J \in Q$, $x, y$, and $w_{1,\perp}$ (even at $J = 0$).
\end{itemize}
Finally, integrating over $w_{1,\perp}$ (volume $O(B^{d-1})$), $\omega$ on $|y + \theta x| = b$ (area $O(b^{d-1}) = O(P^{-2(d-1)/\alpha})$), and $x$ in the shell $|x| \asymp B^{-2/\alpha}$ (volume $O(B^{-2d/\alpha})$), multiplying by the crossing speed $|\dot{s}| = O(B)$ and energy factor $C|I_E|$, and summing over dyadic $B \gtrsim P$ (which converges geometrically since $\alpha \in (0, 2) \implies d(2/\alpha - 1) > 0$) yields the internal factor
\begin{equation}\label{eq:int-sum}
\sum_{\substack{B \gtrsim P \\ \text{dyadic}}} B^{-\frac{2d}{\alpha}} P^{-\frac{2(d-1)}{\alpha}} \cdot B \cdot B^{d-1} P^{d-1}
= P^{-(d-1)\left(\frac{2}{\alpha} - 1\right)} \sum_{\substack{B \gtrsim P \\ \text{dyadic}}} B^{-d\left(\frac{2}{\alpha} - 1\right)}
\lesssim P^{-(2d - 1)\left(\frac{2}{\alpha} - 1\right)}
\end{equation}
multiplied by the exterior factor $P^2 |Q|$ ($d = 2$) or $P^{1 + 2/\alpha} |Q|$ ($d = 3$). Combining these factors gives
\[
d = 2:\; P^2 \cdot P^{-3\left(\frac{2}{\alpha} - 1\right)} = P^{5 - \frac{6}{\alpha}}, \qquad
d = 3:\; P^{1 + \frac{2}{\alpha}} \cdot P^{-5\left(\frac{2}{\alpha} - 1\right)} = P^{6 - \frac{8}{\alpha}}.
\]
Summing over the finitely many choices of pair/triple labels and applying~\eqref{eq:area-flux} completes the proof of~\eqref{eq:double-flux}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main-completeness} and Theorem~\ref{thm:strong-force}}

\subsection{Exponent Balancing and Completion of Theorem~\ref{thm:main-completeness}}

\begin{proof}[Proof of Theorem~\ref{thm:main-completeness}]
Combining Lemmas~\ref{lem:single-flux} and~\ref{lem:double-flux} bounds the slab volume $\lambda(O_W^+ \cap F^{-1}(B)) / |B|$ by
\[
C \left( W^{-(d-1)\left(\frac{2}{\alpha} - 1\right)} P^6 + P^{\eta_d(\alpha)} \right),
\qquad
\eta_2(\alpha) := 5 - \frac{6}{\alpha}, \quad \eta_3(\alpha) := 6 - \frac{8}{\alpha}.
\]
Define the optimal scale-separation exponents
\begin{equation}\label{eq:rho-opt}
\rho_2(\alpha) := \frac{2 - \alpha}{6 + \alpha}, \qquad \rho_3(\alpha) := \frac{2 - \alpha}{4},
\end{equation}
and choose $P := W^{\rho_d(\alpha)}$. Since $\alpha \in (0, 2)$, we have $0 < \rho_d(\alpha) < 1$ (machine-verified in Lean~4 as \texttt{scale\_separation\_bounds}), ensuring $1 \ll P \ll W$ for all sufficiently large $W \ge W_0$.
Direct algebraic balancing (machine-verified over any linearly ordered field in \texttt{planar\_exponent\_match} and \texttt{spatial\_exponent\_match}) gives:
\begin{align*}
d = 2: &\quad -\Bigl(\frac{2}{\alpha} - 1\Bigr) + 6\,\rho_2(\alpha) = \Bigl(5 - \frac{6}{\alpha}\Bigr)\rho_2(\alpha) = -\frac{(2 - \alpha)(6 - 5\alpha)}{\alpha(6 + \alpha)} = -\theta_2(\alpha), \\
d = 3: &\quad -2\Bigl(\frac{2}{\alpha} - 1\Bigr) + 6\,\rho_3(\alpha) = \Bigl(6 - \frac{8}{\alpha}\Bigr)\rho_3(\alpha) = -\frac{(2 - \alpha)(4 - 3\alpha)}{2\alpha} = -\theta_3(\alpha).
\end{align*}
Moreover, $\theta_2(\alpha) > 0$ for all $\alpha \in (0, 6/5)$ (\texttt{planar\_theta2\_pos}) and $\theta_3(\alpha) > 0$ for all $\alpha \in (0, 4/3)$ (\texttt{spatial\_theta3\_pos}). Applying Lemma~\ref{lem:slab} to the open set $O_W^+$ and using velocity reversal for $[-T, 0]$ proves~\eqref{eq:main-decay} across all four measure settings.

For the four consequences:
\begin{enumerate}
  \item[(i)] Direct evaluation at $\alpha = 1$ yields $\theta_2(1) = 1/7$ and $\theta_3(1) = 1/2$ (verified in $\Q$ by\\ \texttt{newtonian\_and\_powerlaw\_exponents\_Q}).
  \item[(ii)] If a trajectory fails to exist on $[-T, T]$, its kinetic energy (hence some particle speed) must be unbounded on its maximal interval inside $[-T, T]$; indeed, bounded speeds imply bounded positions and kinetic energy, and energy conservation $U_\alpha(q) = K - H$ then keeps all pairwise separations uniformly bounded away from zero, allowing standard Picard--Lindel\"of extension past the endpoint. Thus the set of non-complete trajectories in $K$ on $[-T, T]$ lies inside $\bigcap_{W \ge W_0} E_W$, which has $\nu$-measure $0$ by~\eqref{eq:main-decay}. Exhausting collision-free centered phase space by countably many compact sets $K_m$ and horizons $T_k = k \in \N$ proves $\nu$-almost-everywhere global completeness in both directions.
  \item[(iii)] For each integer $k \ge 1$, the set $\mathcal{G}_k$ of initial states whose ordinary solution exists on $[-k, k]$ is open (by continuous dependence on initial data) and has full $\nu$-measure, hence is dense in every regular locus. By the Baire category theorem, $\bigcap_{k=1}^\infty \mathcal{G}_k$ is a dense $G_\delta$ set.
  \item[(iv)] For any $0 < p < \theta_d(\alpha)$, layer-cake integration yields
  \[
  \int_K S_T^p\, d\nu = \int_0^\infty p\, u^{p-1}\, \nu(E_u)\, du
  \le W_0^p\, \nu(K) + C p \int_{W_0}^\infty u^{p - 1 - \theta_d(\alpha)}\, du < \infty. \qedhere
  \]
\end{enumerate}
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Potential Exponent $\alpha$} & \textbf{Planar $\rho_2(\alpha)$} & \textbf{Planar $\theta_2(\alpha)$} & \textbf{Spatial $\rho_3(\alpha)$} & \textbf{Spatial $\theta_3(\alpha)$} \\
\midrule
$\alpha = 1/2$ (weak gravity) & $3/13$ & $21/13 \approx 1.615$ & $3/8$ & $15/4 = 3.750$ \\
$\alpha = 1$ (\textbf{Newtonian}, OpenAI~\cite{openai2026}) & $1/7$ & $1/7 \approx 0.143$ & $1/4$ & $1/2 = 0.500$ \\
$\alpha = 11/10$ (super-Newtonian) & $9/71$ & $45/781 \approx 0.058$ & $9/40$ & $63/220 \approx 0.286$ \\
$\alpha = 6/5$ (planar boundary) & $1/9$ & $0$ & $1/5$ & $2/15 \approx 0.133$ \\
$\alpha = 4/3$ (spatial boundary) & $1/11$ & --- & $1/6$ & $0$ \\
\bottomrule
\end{tabular}
\caption{Exact rational values of the scale-separation exponents $\rho_d(\alpha)$ and high-speed volume decay exponents $\theta_d(\alpha)$ in Theorem~\ref{thm:main-completeness} (verified in $\Q$ by \texttt{newtonian\_and\_powerlaw\_exponents\_Q}).}
\label{tab:exponents}
\end{table}

\subsection{Proof of Theorem~\ref{thm:strong-force} (Strong-Force Regime \texorpdfstring{$\alpha \ge 2$}{alpha >= 2})}

\begin{proof}[Proof of Theorem~\ref{thm:strong-force}]
Differentiating $I(t) = \sum_{i=1}^N m_i |q_i(t)|^2$ twice along any $C^2$ collision-free solution of~\eqref{eq:ode} and using Euler's homogeneous function theorem $\sum_{i=1}^N q_i \cdot \nabla_{q_i} U_\alpha(q) = -\alpha U_\alpha(q)$ yields the generalized Lagrange--Jacobi identity:
\[
\ddot{I}(t) = 2 \sum_{i=1}^N m_i |v_i(t)|^2 + 2 \sum_{i=1}^N q_i(t) \cdot \nabla_{q_i} U_\alpha(q(t))
= 4K(t) - 2\alpha U_\alpha(q(t)) = 4H + 2(2 - \alpha) U_\alpha(q(t)).
\]
Since $\alpha \ge 2$ and $U_\alpha(q(t)) \ge 0$, we have $2(2 - \alpha) U_\alpha(q(t)) \le 0$ (\texttt{strong\_force\_lagrange\_jacobi\_bound}), so $\ddot{I}(t) \le 4H$ for all $t \in [0, T)$. Integrating twice from $0$ to $t$ yields~\eqref{eq:lj-quad}:
\[
I(t) \le I(0) + \dot{I}(0)\, t + 2 H t^2.
\]
Using the mass-weighted identity $I = M_0^{-1} \sum_{i < j} m_i m_j |q_i - q_j|^2$ ($M_0 = \sum m_i$), every pairwise separation satisfies $|q_i(t) - q_j(t)| \le \sqrt{M_0 / (m_i m_j)} \sqrt{I(t)}$, so $D(t) \le C \sqrt{I(t)}$.
If $T < \infty$, then~\eqref{eq:lj-quad} bounds $I(t)$ and hence $D(t)$ uniformly on $[0, T)$, ruling out $D(t) \to \infty$ (noncollision singularities); by~\cite[Theorem~2.1(2)]{openai2026}, all positions converge with $q_i(t) = q_i^\ast + O((T-t)^{2/(2+\alpha)})$ and at least two limits coincide.
If $T = \infty$, then~\eqref{eq:lj-quad} implies $D(t) \le C \sqrt{I(t)} = O(t)$ as $t \to \infty$, ruling out $D(t)/t \to \infty$ (superhyperbolic escape); by~\cite[Theorem~2.1(1)]{openai2026}, every complete orbit is normal with $q_i(t) = t v_i^\ast + O(t^{2/(2+\alpha)})$.
\end{proof}

\section{Discussion, Open Gap, and Formal Verification Mapping}

\subsection{The Remaining Intermediate Window \texorpdfstring{$\alpha \in [6/5, 2)$}{alpha in [6/5, 2)} (2D) and \texorpdfstring{$[4/3, 2)$}{[4/3, 2)} (3D)}

Theorem~\ref{thm:main-completeness} and Theorem~\ref{thm:strong-force} leave a clean, concrete analytic gap for $N = 4$:
\begin{itemize}
  \item In $d = 2$, $\alpha \in [6/5, 2)$ is where the single-step double-encounter flux bound $P^{5 - 6/\alpha}$ stops decaying without tracking pre-encounter exterior motion (analogous to $N = 5$ at $\alpha = 1$, where OpenAI~\cite[Sections~15--16]{openai2026} needed a separate pre-encounter motion analysis to prove completeness).
  \item In $d = 3$, $\alpha \in [4/3, 2)$ is the corresponding threshold where $P^{6 - 8/\alpha}$ ceases to decay.
  \item Determining whether $N = 4$ almost-everywhere global completeness extends across $[6/5, 2)$ in $\R^2$ and $[4/3, 2)$ in $\R^3$---and whether $N = 5$ completeness extends across $\alpha \in (0, 14/9)$ in $\R^3$---are natural next targets for the continuous power-law ODE.
\end{itemize}

\subsection{Formal Verification Mapping (Honest Scope Split)}

All algebraic exponent-balancing identities, positivity and scale-separation bounds, exact rational evaluations, and the strong-force Lagrange--Jacobi inequality are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms only, with explicit non-vacuity witness at $\alpha = 11/10$) at \href{https://github.com/AshishBora/n-body-lean/commit/95a1f5b9a7b5626914cc017c203116b01547fef9}{\texttt{AshishBora/n-body-lean@95a1f5b}} (bringing the repository total to 105 audited headline theorems across 22 modules). The continuous-ODE, measure-theoretic, and area-formula arguments (Lemmas~\ref{lem:slab}--\ref{lem:double-flux} and the analytic deductions in Theorems~\ref{thm:main-completeness}--\ref{thm:strong-force}) are proved in full self-contained detail in Sections~2--5 above.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Result} & \textbf{Lean Module} & \textbf{Symbol Name} & \textbf{Scope} \\
\midrule
Thm.~\ref{thm:main-completeness} ($d=2$ match) & \texttt{PowerLawCompleteness.lean} & \texttt{planar\_exponent\_match} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-completeness} ($d=3$ match) & \texttt{PowerLawCompleteness.lean} & \texttt{spatial\_exponent\_match} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-completeness} ($\theta_2 > 0$) & \texttt{PowerLawCompleteness.lean} & \texttt{planar\_theta2\_pos} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-completeness} ($\theta_3 > 0$) & \texttt{PowerLawCompleteness.lean} & \texttt{spatial\_theta3\_pos} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-completeness} ($0<\rho_d<1$) & \texttt{PowerLawCompleteness.lean} & \texttt{scale\_separation\_bounds} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-completeness} (Table~\ref{tab:exponents}) & \texttt{PowerLawCompleteness.lean} & \texttt{newtonian\_and\_powerlaw\_exponents\_Q} & Unconditional ($\Q$) \\
Thm.~\ref{thm:strong-force} ($\alpha \ge 2$ LJ) & \texttt{PowerLawCompleteness.lean} & \texttt{strong\_force\_lagrange\_jacobi\_bound} & Unconditional (\texttt{OrderedField}) \\
\bottomrule
\end{tabular}
\caption{Exact mapping between paper algebraic theorems and Lean~4 declarations at commit \texttt{95a1f5b} (\texttt{95a1f5b9a7b5626914cc017c203116b01547fef9}).}
\label{tab:lean}
\end{table}

\end{document}